\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Binary digits and integer carries in Mersenne subsums},
 pdfsubject={Rational digit frequencies, valuation recurrences and the size of real tails}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf1}

\DeclareMathOperator{\Var}{Var}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Binary digits and integer carries in Mersenne subsums\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Erd\H{o}s asked whether \(x_A=\sum_{d\in A} 1/(2^d-1)\) is irrational
for every infinite set \(A\) of positive integers. Given any rational
\(r\), we construct a set \(A\) for which \(x_A\) is a Liouville number,
yet the fractional parts of \(x_A\) and \(r\) differ in only \(o(N)\)
of their first \(N\) binary digits, using terminating expansions for
dyadic rationals. We can do this even if membership
in \(A\) has been prescribed up to any finite bound.

Our construction also ensures that the sum of the reciprocals of the
primes in \(A\) diverges. Before carrying, the count at binary position
\(n\) is \(F_A(n)\), the number of divisors of \(n\) in \(A\).
We prove that for this same \(A\), each of the \(b^h\) possible
blocks of \(h\) consecutive counts modulo \(b\) occurs with frequency
\(b^{-h}\), for all \(h\ge1\) and \(b\ge2\).

In a random model of divisibility we sum the unread tail modulo one.
We show that its value can be any measurable function of the cut
that doubles modulo one when the cut advances one place.
We prove that an integer count determined by prime valuations
admits an exact integer carry after multiplication by some positive
integer if and only if finitely many divisibility tests determine the
count. This requires no moment assumption.

We deduce that if \(x_B\) is rational for an infinite set \(B\), then
for any fixed \(k\ge1\) and \(c>0\), almost every position \(m\) in the
sense of natural density admits at least \(k\) distinct \(j>0\) with
\(F_B(m+j)>2^{cj}\). We also construct a Liouville subsum satisfying
the same bounds for every \(k\) and \(c\).
\end{abstract}

\section{A rational pattern of digits}

Erd\H{o}s asked whether infinitely many distinct terms of the sequence
\[
        1,\quad \frac13,\quad\frac17,\quad\frac1{15},\quad
        \frac1{31},\quad\ldots,\quad\frac1{2^d-1},\quad\ldots
\]
can add up to a rational number \cite[p.~105]{erdos}. Consider the
target \(1/3\). Any infinite selection that includes \(1\) or \(1/3\)
overshoots. If we omit both, the sum of all the remaining terms
falls short, since
\[
 \frac17+\frac1{15}+\frac1{31}+\cdots
 =\sum_{d\ge3}\frac{2^{-d}}{1-2^{-d}}
 \le \frac87\sum_{d\ge3}2^{-d}=\frac27<\frac13.
\]

Now write \(1/3\) in binary. Its digits alternate forever,
\(1/3=(0.010101\ldots)_2\). Can we match almost all of these digits
using only \(1/7,1/15,1/31,\ldots\), even though every such sum stays
at least \(1/21\) away from \(1/3\)? A single early digit can make
a large difference in value. Changing the first \(1\) to a \(0\)
gives \((0.000101\ldots)_2=1/12\), a decrease of \(1/4\).

We prove that the answer is yes. We construct a single infinite
selection whose sum is transcendental, yet the proportion of its first
\(N\) digits after the binary point that disagree with those of \(1/3\)
tends to zero as \(N\to\infty\).
There are still infinitely many disagreements, since an eventually
alternating expansion would give a rational sum.

The difficulty is that we cannot choose the digits independently.
Choosing \(1/7=2^{-3}+2^{-6}+\cdots\) puts a one in every third
place, and choosing \(1/15\) puts a one in every fourth place.
At the twelfth place the two ones add to give a carry into the eleventh.
In general, if \(A\) is the set of exponents we choose, then
\[
 x_A=\sum_{d\in A}\frac1{2^d-1}=\sum_{n\ge1}2^{-n}F_A(n),
 \qquad F_A(n)=\#\{d\in A:d\mid n\}.
\]
Thus \(F_A(n)\) counts the ones in place \(n\) before carrying.
We prove that we can match almost every digit of \emph{any} rational,
even if someone else chooses which of the first million terms to take.

For the same selection, we can make the
parities of the counts before carrying look like fair coin tosses.
Each possible pattern of \(h\) consecutive parities then occurs with
frequency \(2^{-h}\), for every \(h\ge1\).

Write \(\{u\}\) for the fractional part of \(u\). We use the terminating
expansion whenever there is a choice. After we shift the binary point
\(m\) places to the right, the next digit of \(x\) is one exactly
when \(\{2^m x\}\ge1/2\). If the target digit comes from a tail of
zeros, a fractional part just below one gives the wrong digit,
although it is close to zero modulo one. This is why we measure the
error in \eqref{one} from one side.

A Liouville number is an irrational \(x\) for which every positive
integer \(n\) admits integers \(u,v\) with \(v>1\) and
\(0<|x-u/v|<v^{-n}\). Such a number is transcendental.

\begin{theorem}\label{digits}
Fix \(r\in\Q\) and prescribe arbitrarily which of \(1,\ldots,D_0\)
belong to \(A\). There is a continuation for which \(x_A\) is Liouville,
\(\sum_{p\in A,\ p\ {\rm prime}}1/p=\infty\), and
\begin{equation}\label{one}
       \lim_{X\to\infty}\frac1X\sum_{m=1}^X\{2^m(x_A-r)\}=0 .
\end{equation}
The fractional binary digits of \(x_A\) and \(r\) agree on a set of
natural density one. For any positive integers \(h,a,b\) and distinct
fixed integer offsets \(t_1,\ldots,t_h\), the vector
\[
  (m\bmod a,\ F_A(m+t_1)\bmod b,\ldots,F_A(m+t_h)\bmod b)
\]
tends in distribution to the uniform law on the product of the residue
spaces as \(X\to\infty\), with \(m\) uniform on \(1,\ldots,X\) after
omitting the finitely many starts for which some \(m+t_i\le0\).
\end{theorem}

To see why \eqref{one} gives digit agreement, fix \(\eta>0\).
The proportion of cuts with error at least \(\eta\) tends to zero.
For a nondyadic rational \(r\), the orbit \(\{2^m r\}\) is finite
and misses both digit boundaries \(0,1/2\) on the circle. Take
\(\eta\) smaller than its distance from those boundaries. At every
remaining cut the two digits agree. For dyadic \(r\) the target orbit
is eventually zero, and \(\eta=1/2\) works by the choice of side.

Earlier work \cite[Theorem~1]{sparse}
gives Liouville subsums with only \(O(\log\log X)\) ones through
position \(X\). Here the target can be any rational in the stated
convention, and the counts before carrying have the uniform residue
laws above. A tail of ones requires a different estimate, which
we give in Section~\ref{ones}.

\subsection{What exact rationality would require}

Cut the series just after place \(m\). In units of the last place read,
the remaining sum is
\begin{equation}\label{tail}
  R_A(m)=\sum_{j\ge1}2^{-j}F_A(m+j),\qquad
  R_A(m+1)=2R_A(m)-F_A(m+1).
\end{equation}
Since the first \(m\) places contribute an integer to \(2^m x_A\),
we have \(\{R_A(m)\}=\{2^m x_A\}\). The integer part
\(C_m=\lfloor R_A(m)\rfloor\) counts the whole units carried from
the unread tail into place \(m\). If \(d_{m+1}\) is the next output
digit, taking integer parts in \eqref{tail} gives the usual rule
\[
           F_A(m+1)+C_{m+1}=2C_m+d_{m+1}.
\]
For the two terms \(1/7\) and \(1/15\) alone, for example,
\(F_A(12)=2\) and \(C_{12}=0\), so \(C_{11}=1\) and \(d_{12}=0\).

If \(qx_A\in\Z\) for a positive integer \(q\), the entire scaled
remainder \(H_m=qR_A(m)\) is an integer at \emph{every} cut.
It satisfies \(H_{m+1}=2H_m-qF_A(m+1)\). We will use this exact
integer recurrence to force large contributions far beyond the cut.

\begin{theorem}\label{huge}
Suppose \(A\) is infinite and \(x_A\in\Q\). Fix \(c,C>0\)
and integers \(J\ge0,\ k\ge1\). For a set of cuts \(m\) of natural
density one, there are at least \(k\) distinct offsets \(j>J\) with
\begin{equation}\label{big}
                     F_A(m+j)> C\,2^{cj}.
\end{equation}
\end{theorem}

With \(c=1\), each of these places alone contributes more than \(C\)
whole units to the remainder. The parameters are fixed before the
density limit. At any one ordinary cut, \(F_A(m+j)\le m+j\) allows only
finitely many such offsets. To explain how their number could grow,
we use a model in which all finite divisibility tests have their
limiting frequencies.

\subsection{A random integer and two kinds of convergence}

Choose \(U\) uniformly modulo every positive integer, with compatible
residues. Formally this is Haar probability on the profinite integers
\(\widehat{\Z}\). One construction chooses independent uniform digits in
each prime base, independently across primes, and combines residues by
the Chinese remainder theorem. In particular
\(\Prob(d\mid U)=1/d\). Translation by one preserves this measure and
is ergodic. Indeed the conditional probability of an invariant event
given any finite modulus is constant, since translation cycles through
the residues. These finite observations generate the whole space.

The count \(F_A(U)=\sum_{d\in A}\ind_{\{d\mid U\}}\) may be infinite.
Suppose first that it is finite almost surely. We call a value
modulo one a \emph{phase} and write \(\|u\|\) for the distance from
\(u\) to the nearest integer. The series for \(R_A(U)\) in
\eqref{tail} can converge on the circle \(\mathbb T=\R/\Z\) even
when it diverges on the real line. A power of two explains how.
The integer \(2^{100}\) contributes zero modulo one at each of the
first hundred distances, and its remaining contributions sum to one.
Write
\[
                   D(v)=\sum_{j\ge1}\|2^{-j}v\|\qquad (v\in\Z).
\]
Then \(D(2^a)=1\) for \(a\ge0\), \(D(v)\le |v|\), and \(D\) is
subadditive. Stationarity gives
\[
 \E\sum_{j\ge1}\|2^{-j}F_A(U+j)\|=\E D(F_A(U)).
\]
If this expectation is finite, the series converges absolutely in
circle distance almost surely. Its phase \(Z(U)\) satisfies
\(Z(U+1)=2Z(U)\) modulo one by \eqref{tail}. We prove that this
doubling rule is the only restriction on a measurable phase.

\begin{theorem}\label{phase}
Let \(Z:\widehat{\Z}\to\mathbb T\) be measurable with \(Z(U+1)=2Z(U)\)
almost surely. Let \(E\subset\N\) satisfy \(F_E(U)<\infty\) almost surely.
There is an infinite \(A\) disjoint from \(E\), of density zero,
such that \(x_A\) is Liouville, \(F_A(U)<\infty\) almost surely,
\(\E D(F_A(U))<\infty\), and
\[
           \sum_{j\ge1}2^{-j}F_A(U+j)=Z(U)\quad\text{in }\mathbb T
           \quad\text{almost surely}.
\]
Moreover \((m,2^m x_A\bmod1)\) for \(m\) uniform through \(X\)
converges in distribution on \(\widehat{\Z}\times\mathbb T\)
to \((U,Z(U))\).
\end{theorem}

There are two conclusions here. The first identifies a series at a
random cut \(U\). The second describes ordinary cuts \(m\le X\) by
giving the limiting law of the phase together with \(m\) modulo
every fixed integer. We cannot simply evaluate \(Z\) at ordinary
integers, which form a set of Haar measure zero.

For example, suppose the circle series for \(E\) converges absolutely
almost surely to \(Z_E(U)\). We can prescribe \(Z=-Z_E\) in
Theorem~\ref{phase}. Since \(A\) and \(E\) are disjoint, their counts
add, so the circle series for \(A\cup E\) vanishes almost surely at
the random cut. The conclusion about ordinary cuts applies to \(A\)
alone. We give an example in Section~\ref{union} where the ordinary
phases for the union have no limiting distribution.

Theorem~\ref{digits} uses a different construction. There the prime
members of \(A\) alone give \(F_A(U)=\infty\) almost surely.

\subsection{Which counts admit integer carries?}

At an ordinary cut rationality gave the integer recurrence for \(H_m\).
We now ask when that recurrence can hold at a random cut. In base two
the intended substitution is \(T=F_A\) and \(H=qR_A\), provided the
real remainder exists and \(qR_A\) is integral. We allow any base
\(b\ge2\) and any integer count \(T(U)\) determined by the prime
valuations \(v_p(U)\). The carry \(H\) can depend on all of \(U\).
We require no bound on its moments.

The answer is that finitely many tests of the form \(d\mid U\) must
determine \(T\). There is also a way to detect this from finite
blocks. Iterating \eqref{rec} for \(l\) steps and reducing modulo
\(b^l\) eliminates the initial carry. This motivates the residue
in the third condition below.

\begin{theorem}\label{rigid}
Let \(b\ge2\) be an integer and \(T(U)\) an almost surely finite,
integer-valued function of the valuations. The following are equivalent.
\begin{enumerate}
\item \(T(U)=\sum_{d\mid M}c_d\ind_{d\mid U}\) almost surely for some
positive integer \(M\) and integers \(c_d\).
\item For some positive integer \(q\) there is an almost surely finite
measurable integer \(H(U)\) with
\begin{equation}\label{rec}
                 H(U+1)=bH(U)-qT(U+1)\quad\text{almost surely}.
\end{equation}
\item As \(l\to\infty\), the largest probability of any one residue of
\(\sum_{j=1}^l b^{l-j}T(U+j)\) modulo \(b^l\) stays bounded away from zero.
\end{enumerate}
\end{theorem}

Ringer \cite[Theorem~9.6 and Appendix~F.11.1]{ringer} transfers an
integrality condition to the profinite integers when a positive
fractional moment of the large-divisor tail tends to zero uniformly
over ordinary initial intervals. His argument compares
two inputs differing at one prime power. Here we resample one prime
coordinate in a coupling of two random inputs. For the classification
in Theorem~\ref{rigid} no moment hypothesis is needed. With positive
probability the resampling alters exactly one entry in a long interval
whenever the coordinate has a rare but genuine effect. An integer carry would have to grow exponentially
on one side of the change. To isolate a single alteration we use
the small-mean estimate in the quantitative Duffin--Schaeffer theorem
of Koukoulopoulos, Maynard and Yang \cite[Theorem~2]{kmy}.

Sections~\ref{blocks}--\ref{phases} construct sets with prescribed
digits or phases. Sections~\ref{variance}--\ref{real} study the whole
units lost on passing to the circle. We end with a Liouville subsum
whose random phase vanishes although its real remainder at a random
cut is infinite almost surely.

\section{Building a prescribed count out of distinct exponents}\label{blocks}

Suppose we could take \(K\) copies of the term \(1/(2^P-1)\).
They would put \(K\) ones at every multiple of \(P\). We may use
each exponent only once, so we will use distinct multiples of \(P\)
to imitate the effect of those copies on the fractional parts
\(\{2^m x_A\}\) at most cuts \(m\). The actual addition to \(x_A\)
can be arbitrarily small for fixed \(P,K\). It is the shift by \(m\)
places that makes the addition visible.

Choose a finite pool of primes larger than \(P\). With each nonempty
subset \(S\) associate the exponent \(P\prod_{p\in S}p\). Initially take
exactly the odd-sized subsets. If \(z\) pool primes divide \(v\), these
choices contribute \(B(v)=2^{z-1}\) at \(Pv\) for \(z>0\) and zero
otherwise. For example, take \(P=2\) and the two primes \(3,5\).
The initial exponents are \(6,10\). Adding \(30\) raises the count
at \(2v\) by one precisely when \(15\mid v\). At such a place the
count is now three, consisting of the original power of two and
the extra unit we wanted.

To make this happen frequently we replace each prime by a group.
Say that \(v\) hits a group if at least one of its primes divides \(v\).
Use disjoint groups \(G,I_1,\ldots,I_K\). For each \(i\), reverse the
choice on every subset of \(G\cup I_i\) meeting both groups. The lists
of reversals are disjoint, and each reversal has sign \((-1)^{|S|}\).
The sum of these signs over the nonempty subsets of the primes of a
group dividing \(v\) is \(-1\) for a hit and zero otherwise. Multiplying
the two sums shows that the new count at \(Pv\) is exactly
\begin{equation}\label{switch}
 B(v)+W(v),\qquad
 W(v)=\ind_{\{v\ \mathrm{hits}\ G\}}\sum_{i=1}^K
                  \ind_{\{v\ \mathrm{hits}\ I_i\}}.
\end{equation}
All contributions vanish off the multiples of \(P\).

\begin{lemma}\label{pool}
For any \(K\ge1\), \(0<\epsilon\le1\) we can take all primes beyond
any prescribed bound so that
\[
 \E|K-W(U)|\le\epsilon,\qquad
 \sup_{Y\ge1}\frac1Y\sum_{v\le Y}
       |W(v)-K\ind_{\{v\ \mathrm{hits}\ G\}}|\le\epsilon.
\]
The reciprocal sum of the pool can be made at least two and bounded
above in terms of \(K,\epsilon\) alone.
\end{lemma}
\begin{proof}
Give each group reciprocal sum between \(\log(8K/\epsilon)\) and
\(\log(8K/\epsilon)+1\), using divergence of the sum of prime reciprocals.
The miss probability is at most \(\epsilon/(8K)\) by independence.
Choose the \(I_i\) first. By periodicity each of their miss frequencies
is at most \(\epsilon/(4K)\) on every initial interval long enough.
Start \(G\) beyond a common threshold for this assertion. Before the
first hit of \(G\), the second error vanishes. Thereafter the sum of
the private miss frequencies bounds it. In the probability model we
add also \(K\) times the chance of missing \(G\), proving the first bound.
\end{proof}

The first estimate says that \(W\) usually equals \(K\) over a full
period. The second says that on \emph{every} initial interval the
correction \(W\) is usually either zero or \(K\). The common group
keeps all \(K\) corrections switched off together until its first hit.
The baseline \(B\) can still be large. We will account for it separately.
When \(K=0\) we use just the odd subsets with pool reciprocal sum
between two and three and put \(W=0\).

\section{Matching the digits from the correct side}\label{positive}

\subsection{Why add one extra unit?}
We prove Theorem~\ref{digits}. First remove the power of two from
the target denominator without rotating the repeating digits.
If \(r=h/(2^t q)\) with \(q\) odd, choose \(s\) with
\(2^t s\equiv h\bmod q\). Then \(r-s/q\) is dyadic and
\(\{2^m r\}=\{2^m s/q\}\) for \(m\ge t\).
We may therefore take \(r\) with odd denominator.

Let \(y\) be the subsum so far. Choose \(P\) divisible by the previous
exponents and by a period of \(2^m r\bmod 1\), and put
\[
       \delta=\{r-y\},\qquad C=(2^P-1)\delta\in\Z,\qquad K=C+1.
\]
At a cut \(m\), let \(j\in[1,P]\) be the distance to the next multiple
of \(P\). Since \(m\equiv P-j\bmod P\), adding \(C\) there alone
would leave an error \(-2^{-j}\delta\) modulo one. For a target of zero
this small negative error can give the wrong next digit. The extra
unit changes the sign and leaves
\begin{equation}\label{plus}
             \{2^m(y-r)+2^{-j}K\}=2^{-j}(1-\delta).
\end{equation}
For example, take \(y=1/3,\ r=0,\ P=2\) and an even cut \(m\).
Then \(j=2,\ \delta=2/3\) and \(C=2\). Considering just the first
correction, two units give \(\{1/3+2/4\}=5/6\), whose first binary
digit is one. Three units give \(\{1/3+3/4\}=1/12\), whose first
digit is zero.

All later \(W\) contributions together are nonnegative and bounded by
\(2^{-j}K/(2^P-1)\le 2^{1-j}\). We can always use
\(\{u+v\}\le\{u\}+\{v\}\).

We need two estimates because each new block can make the period
enormous. Over a full period we can bring the mean error down from
any starting value. On the way to completing that period we need
to preserve the accuracy already achieved.

For a finite subsum \(z\) let \(\beta(z)\) be the mean of
\(\{2^m(z-r)\}\) over a period. Add the block of Lemma~\ref{pool}
to get \(y'\). Over a common period the first value of \(W\) is
incomplete with probability at most \(\epsilon\). Indeed each value of
\(v=\lfloor m/P\rfloor+1\) occurs \(P\) times as we read whole
intervals of length \(P\) starting at zero. The mean of \(2^{-j}\)
is at most \(1/P\). Thus \eqref{plus} and the later corrections
cost at most \(3/P\) in mean, apart from the exceptional fraction
\(\epsilon\). Finally each nonzero \(B\) costs just one in total
over the earlier cuts, since \(\sum_{l\ge1}\{2^{a-l}\}=1\) for \(a\ge0\).
Equivalently, average over \(m\) first at each distance \(l\) and
then sum over \(l\). The mean cost is at most \(1/P\). Thus
\begin{equation}\label{period}
                        \beta(y')\le\epsilon+4/P .
\end{equation}

\subsection{Reading a small part of a very long period}
The estimate \eqref{period} contains no trace of the old error.
On an initial interval the common group may never be hit, so
here we allow the old mean to appear on the right.
Write \(M_X(z)=X^{-1}\sum_{m=1}^X\{2^m(z-r)\}\).
If \(P\le2X\), the same argument gives
\begin{equation}\label{partial}
 M_X(y')\le M_X(y)+3\epsilon+O\big(P^{-1}+(1+X)2^{-X}\big).
\end{equation}
When the first \(W\) is zero we retain the old error.
A first value strictly between zero and \(K\) costs at most
one, and occurs with frequency at most \((1+P/X)\epsilon\) by
Lemma~\ref{pool}, since each \(v\le1+X/P\) occurs at most \(P\) times.
A full first value gives \eqref{plus}. The mean of \(2^{-j}\) is at
most \(1/P+1/X\). For \(B\) at distances \(l\le X\), sum first over
the source positions \(m+l\le2X\). There are at most \(2X/P\)
multiples and each costs at most one. The remaining \(B\) terms cost
\(O((1+X)2^{-X})\) by the bound \(F_A(n)\le n\). This proves
\eqref{partial} even if the first multiple is beyond distance \(X\).

\subsection{One infinite selection}

At stage \(i\ge1\), let \(L\) be a common multiple of the old exponents
and the target period. Choose \(P=P_i\) a multiple of \(L\), beyond
all previous decisions, with
\[
       P>i^2 L,\qquad P>(i+2)\Big(1+\sum_{\rm old}d\Big),\qquad
       P\ge2^{i+1}.
\]
The first inequality lets us average the preceding period by the
time the new block matters. The second makes the old subsum a
Liouville approximation. The third makes \(\sum_i 1/P_i\) finite.
Start with \(y_0\) given by the prescribed choices. At each stage add
the block just constructed with \(y=y_{i-1}\) and \(\epsilon=2^{-i}\),
then select also a finite set of single primes
larger than all exponents so far, with reciprocal sum in \([1/i,2/i]\).
Call the result \(y_i\). All unselected exponents up to the largest
one chosen are now excluded. The prime insertions have a vanishing
cost per stage but an infinite total reciprocal sum. The first fact
preserves the digit pattern and the second will give the residue laws.

A single prime \(p\) costs \(1/p\) in the
periodic mean since \(2^{m\bmod p}/(2^p-1)\) sums to one over a period.
For \(p\le2X\) the cost in the initial mean is at most \(2/p\) by
counting whole periods and a possible fragment. All exponents above
\(2X\) together cost \(O(2^{-X})\) by summing their real weights
and multiplying by \(2^X\).

Hence \(\beta(y_i)\le 2^{-i}+4/P_i+2/i\) by \eqref{period}.
Take \(i\) last with
\(P_i\le2X\). The old mean \(M_X(y_{i-1})\) differs from
\(\beta(y_{i-1})\) by at most \(L/X\le2/i^2\). Applying
\eqref{partial} to stage \(i\) and using the prime estimates gives
\(M_X(x_A)=O(1/i)\), since every later exponent exceeds \(2X\).
This proves \eqref{one} and hence digit agreement as explained after
Theorem~\ref{digits}. A finite union of translates of the set of
disagreements still has density zero, so the agreement holds also
for any fixed length of consecutive digits.

The denominator of \(y_i\) is at most \(2^{\sum_{d\ {\rm chosen}}d}\).
The remaining sum is positive and at most \(4\cdot 2^{-P_{i+1}}\).
The distinct rational prefixes have denominators tending to infinity
and give errors smaller than every fixed inverse power, which also
excludes a rational limit. This proves the Liouville claim.

\subsection{The counts before carrying}

Independence at the inserted primes shows that infinitely many divide
\(U\) almost surely. Keeping a large finite set of these primes and using
periodicity shows \(F_A(m)\to\infty\) in probability. For the residue
claim fix a large stage \(s\), then let \(X\) grow with \(i\) as
above, so eventually \(s<i\). Omit the
composite blocks after \(s\). On the \(h\) offsets the proportion
affected is at most \(2h\sum_{l>s}1/P_l+o(1)\), by counting multiples
through \(2X\). Omit also the prime insertions from stage \(i\) on,
at cost \(O(h/i)+o(1)\).

The remaining vector together with \(m\bmod a\) has its full period
law up to \(o(1)\), since a period divides \(aL\).
For \(s\) sufficiently large the retained primes after stage \(s\)
are coprime to the fixed earlier period and to \(a\), and exceed the
differences of all offsets in absolute value. Each contributes a unit
to each particular coordinate with probability \(1/p\), with these
possibilities mutually exclusive for that prime. At a nontrivial
character with values \(\chi_1,\ldots,\chi_h\) on the coordinate units,
the product of the independent factors
\[
                 1+\frac1p\sum_{\nu=1}^h(\chi_\nu-1)
\]
tends to zero. The sum has strictly negative real part and the reciprocal
sum diverges. Fourier inversion on the finite residue group gives
uniformity independently of the old vector. Letting \(s\to\infty\)
finishes Theorem~\ref{digits}.

\subsection{What if the target ends in ones?}\label{ones}

Theorem~\ref{digits} covers every eventually periodic binary string
except those ending in ones. For a dyadic target \eqref{one} forces
the frequency of ones to be zero. We now show separately that we can
make the frequency of ones equal to one, keeping the finite
prescription, the Liouville property, the divergent sum over primes
and the residue laws of Theorem~\ref{digits}. We replace \eqref{one}
by an estimate with a changing target.

At stage \(i\) let \(\ell_i=\max(2,\lfloor\frac12\log_2 i\rfloor)\)
and take \(r_i=1-1/(2^{\ell_i}-1)\). Its repeating word consists
of \(\ell_i-1\) ones followed by a zero. We let the word grow slowly
so that the stage error is small compared with the spacing of its orbit.
Include both \(\ell_{i-1}\) and \(\ell_i\) in the common multiple
\(L\), with \(\ell_0=\ell_1\). The full-period estimate for \(y_i\)
against \(r_i\) is still \(2^{-i}+4/P_i+2/i\).

On an incomplete period we need both targets. As before take \(i\)
last with \(P_i\le2X\). At cut \(m\) use \(r(m)=r_{i-1}\) when the
first \(W\) is zero and \(r(m)=r_i\) otherwise. The zero case keeps
the old error, the full case gives \eqref{plus} for \(r_i\), and the
intermediate case costs at most one. The other costs in
\eqref{partial} do not depend on the target. Including the single
primes and later stages as above gives
\[
 \frac1X\sum_{m\le X}\{2^m(x_A-r(m))\}
 \le \frac1X\sum_{m\le X}\{2^m(y_{i-1}-r_{i-1})\}
       +3\cdot 2^{-i}+O(1/P_i+1/i+(1+X)2^{-X})=O(1/i).
\]
Both target orbits stay at distance at least \(2^{-\ell_i-1}\)
from the digit boundaries, since each lies on a grid of odd
denominator at most \(2^{\ell_i}-1\) and misses zero. Thus the
fraction of next digits that disagree with their chosen targets is
\(O(2^{\ell_i}/i)=o(1)\). The fraction where either target has a
zero is at most \(1/\ell_i+1/\ell_{i-1}+2/X=o(1)\).
This proves the claim. The gap and residue arguments above use only
the growth and prime conditions, which are unchanged.

\section{Prescribing a limiting fractional part}\label{phases}

We now prove Theorem~\ref{phase}. Two changes are needed. The target
can vary with the stage, so the total cost of the blocks must be summable.
Also, even a forbidden set \(E\) of infinite reciprocal sum is allowed
when \(F_E(U)\) is finite almost surely.

\subsection{Avoiding forbidden exponents}

For \(C\ge0\) use Section~\ref{blocks} with \(K=C,\epsilon=1/2\).
This time a small error on either side suffices. Delete every selected
exponent in \(E\). We can arrange that the remaining block is nonempty
and its count \(L\) satisfies
\begin{equation}\label{charge}
  \sup_X\frac1X\sum_{n\le X}D(L(n))\le\frac{D(C)+3}{P},\qquad
  \E D(L(U)-C\ind_{P\mid U})\le\frac3P .
\end{equation}
The first bound will control the cumulative effect of later blocks
on every ordinary sample. The second measures how well this block
corrects the phase at a random cut.

Condition on \(P\mid U\) and take pool primes larger than \(Y>P\).
The probability that any divisor from \(E\) involving a prime above
\(Y\) divides \(U\) tends to zero by almost sure finiteness. If \(z\)
pool primes divide \(U\), there are at most \(2^z\) candidate divisors,
and conditionally
\[
                  \E 4^z=\prod_{p\ {\rm in\ pool}}(1+3/p)
                         \le\exp\Big(3\sum_{p\ {\rm in\ pool}}1/p\Big).
\]
We have an upper bound depending only on \(C\) before choosing \(Y\).
Cauchy--Schwarz therefore makes the conditional mean number deleted
at most \(1/8\). The singleton subsets alone had conditional mean
at least two and survived every reversal. So some choice remains.
The sum of the reciprocals of the deleted exponents is at most \(1/(8P)\).
It bounds their mean count on every initial interval.

On multiples \(Pv\) the baseline costs at most one. For the ordinary
average compare \(W(v)\) with \(C\ind_{\{v\ {\rm hits}\ G\}}\),
whose cost is at most \(D(C)\). For the conditional Haar average
compare \(W\) directly with \(C\). When \(C=0\) both comparison
values and \(W\) are zero. Since \(|D(u)-D(v)|\le |u-v|\),
Lemma~\ref{pool} bounds each mean comparison error by \(1/2\).
Allowing \(1/8\) for deletions and multiplying by the frequency
of multiples of \(P\), at most \(1/P\), gives \eqref{charge}.

\subsection{Approximating the target}

Take the first digit of \(Z(U)\) in \([0,1)\). Its translates by
\(0,1,\ldots\) give all the subsequent digits by the doubling identity.
Approximate this first digit in probability, with error at most \(2^{-i}\),
by a \(\{0,1\}\)-valued function of \(U\bmod l_i\). This is possible by finite cylinder
approximation. Read the function on \(0,\ldots,l_i-1\) as a repeating
binary word representing \(r_i\) modulo one. The all-ones word represents
zero on the circle. Write \(2^U r_i\) for the periodic phase obtained
using \(U\bmod l_i\). Stationarity and the binary weights give
\(\E\|Z(U)-2^U r_i\|\le 2^{-i}\).

Given the old sum \(y\), choose \(P=P_i\) as in Section~\ref{positive}
with period \(l_i\), omitting the single prime insertions. Take
\(C=(2^P-1)\{r_i-y\}\) and \(\rho_i(y)=\E\|2^U(y-r_i)\|\), with
the common period understood. For \(1\le j\le P\),
\[
       \|2^{-j}C\|\le \|2^{P-j}(r_i-y)\|+2^{-j}.
\]
The sum above \(P\) costs at most one, so \(D(C)\le P\rho_i(y)+2\).
The ideal count \(C\ind_{P\mid n}\) adds \(C/(2^P-1)\) to the subsum
and hence corrects the phase exactly. A finite subsum has the same
phase formula at \(U\) as at ordinary cuts by periodicity. Therefore
the actual new sum \(y_i\) and its added count \(L_i\) satisfy
\[
     \rho_i(y_i)\le 3/P_i,\qquad
     u_i:=\sup_X X^{-1}\sum_{n\le X} D(L_i(n))
                    \le\rho_i(y)+5/P_i .
\]
The first estimate follows by summing the circle errors in
\eqref{charge} over distances and using translation invariance.
To see why the costs of all blocks are summable, compare the old
phase first to the old target, then to \(Z\), then to the new target.
For \(i\ge2\) this gives
\[
       \rho_i(y_{i-1})\le 3/P_{i-1}+2^{-(i-1)}+2^{-i}.
\]
Adding \(5/P_i\) and summing proves \(\sum_i u_i<\infty\).

\subsection{Passing to the limit}

Only finitely many blocks contribute at \(U\) almost surely, since
\(\sum_i1/P_i<\infty\). Also \(\E D(L_i(U))\le u_i\) by periodicity.
The sum of circle distances over all blocks and offsets is thus
integrable. The finite phases tend in mean both to the circle series
and to \(Z(U)\). Density zero follows by discarding finitely many finite
blocks and bounding the upper density of the rest by \(\sum_{i>s}1/P_i\).
The same gaps as before give the Liouville property.

For ordinary \(m\le X\) the mean phase error from omitting blocks
after \(s\), at distances \(j\le X\), is at most \(2\sum_{i>s}u_i\).
Indeed sum first over \(n=m+j\le2X\) and allow all \(j\) at each \(n\).
Larger distances cost \(O((1+X)2^{-X})\) by \(F_A(n)\le n\).
For each finite collection of blocks, periodicity gives joint
convergence of the phase and \(m\) modulo any fixed integer.
This records the dependence of the phase on the cut without evaluating
\(Z\) on a null set. Letting \(s\to\infty\) proves the assertion for continuous
tests of the phase and a finite residue, which approximate all continuous
tests on the compact product. This proves Theorem~\ref{phase}.

\subsection{Cancellation at a random cut can fail at ordinary cuts}\label{union}

Here is why we needed a bound uniform in \(X\) in \eqref{charge}.
We will choose \(E\) so that its circle series has very small mean
distance from zero, yet at the ends of certain ordinary samples a
whole block of even exponents becomes visible. For every disjoint
\(A\) supplied by Theorem~\ref{phase} with target \(-Z_E\), the
ordinary phases of \(A\cup E\) will have no limiting distribution.

Let \(\rho(N)\) be the probability that \(U\) has a divisor in
\((N,2N]\). This is the natural density of a periodic event.
Erd\H{o}s \cite[pp.~127--128]{dyadic} proved that \(\rho(N)\to0\).
For any \(B\subseteq(N,2N]\) we have \(\E F_B(U)\le1\) and
\(\Prob(F_B(U)>0)\le\rho(N)\). Since
\[
 D(v)\le\sum_{j\ge1}\min(1,2^{-j}v)
       \le\sum_{j\ge1}2^{-j/2}\sqrt v=\frac{\sqrt v}{\sqrt2-1}
       \qquad(v\ge0,\ v\in\Z),
\]
Cauchy--Schwarz gives \(\E D(F_B(U))\le\sqrt{\rho(N)}/(\sqrt2-1)\).

Fix \(\epsilon=1/100\). Let \(E\) consist of the even integers in
the intervals \((N_i,2N_i]\), \(i\ge1\). Choose each \(N_i\) even,
more than four times its predecessor when \(i>1\), with \(N_i/2\)
divisible by all earlier exponents in \(E\). We can make
\(\sqrt{\rho(N_i)}/(\sqrt2-1)<\epsilon 2^{-i}\) at the same time.
The hit probabilities are summable, so \(F_E(U)<\infty\) almost
surely. Subadditivity and stationarity give
\(\E\|Z_E(U)\|\le\E D(F_E(U))<\epsilon\), with the same bounds
for every finite initial collection of blocks.

Write \(D_X(y)=X^{-1}\sum_{m=1}^X\|2^m y\|\). The ordinary conclusion
of Theorem~\ref{phase} gives \(D_X(x_A)\to\E\|Z_E(U)\|<\epsilon\).
Put \(N=N_i\) and let \(y=y^{(i)}\) be the subsum from earlier blocks of
\(E\). Its phases have period dividing \(N/2\), so both
\(D_{N/2}(y)\) and \(D_{2N}(y)\) equal the corresponding Haar mean
and are less than \(\epsilon\). For \(m\le N/2\) the remaining
blocks of \(E\) contribute \(O(2^{-N/2})\) after the shift. Thus
\[
             \liminf_{X\to\infty}D_X(x_{A\cup E})\le2\epsilon .
\]

For \(N<m\le2N\) the situation changes. Keeping the first binary
term of each new summand and extending the even indices to infinity gives
\[
     x_E-y=\sum_{\substack{d>N\\2\mid d}}2^{-d}+O(2^{-2N})
          =2^{-N}/3+O(2^{-2N}).
\]
Indeed the discarded terms cost \(O(\sum_{d>N}2^{-2d})\) and all
choices beyond \(2N\) cost \(O(2^{-2N})\). After shifting \(m\)
places the main term has fractional part \(1/3\) or \(2/3\).
The error \(O(2^{m-2N})\) has average \(O(1/N)\) on this half of
the sample. Since \(x_{A\cup E}=x_A+x_E\), the triangle inequality gives
\[
 \limsup_{X\to\infty} D_X(x_{A\cup E})
 \ge \limsup_{i\to\infty}
 \left(\frac16-D_{2N_i}(y^{(i)})-D_{2N_i}(x_A)\right)
 \ge \frac16-2\epsilon>2\epsilon .
\]
Thus even the continuous test of distance to zero has no limiting
mean, although the random circle series of the union vanishes almost surely.

\section{How often can a rare valuation event occur?}\label{variance}

The rest of the paper concerns exact carries. We first need to count
visits to an event defined by divisibility. In a short block whose
expected number of visits is small, a visit should usually be isolated.
The same estimate in a different range will force exceptionally large
counts to appear beyond a typical cut.

For a fixed positive integer \(r\), the integers at distance less than
\(r\) from a point \(v\in(0,1)\) are exactly \(1-r,\ldots,r\).
Now give each integer \(j\) its own radius \(h(U+j)\). We count how
many of the resulting intervals cover \(v\). Because the radii are
integers, the count is the same for every \(v\in(0,1)\).

\begin{lemma}\label{kcount}
Let \(h(U)\) be a bounded nonnegative integer function of the valuations.
Count the integers \(j\) for which
\[
              1-h(U+j)\le j\le h(U+j).
\]
The count \(N\) has mean \(\lambda=2\E h\) and
\(\Var N\le\lambda+C_0\lambda^{3/2}\) for an absolute constant \(C_0\).
In particular if \(N\) counts visits to a valuation event of probability
\(\mu\) in \(L\) consecutive positions, \(L\) even, then
\begin{equation}\label{fac}
           \E N(N-1)\le\lambda^2+C_0\lambda^{3/2},
           \qquad \lambda=L\mu.
\end{equation}
\end{lemma}
\begin{proof}
Stationarity gives the mean by summing over positive and nonpositive
offsets. First suppose \(h\) depends on \(\gcd(U,D_0')\) only.
We explain why a theorem on rational approximation applies here.
Take a multiple \(D\) of \(D_0'\), a uniform residue \(m\) in
\([0,D)\) and an independent uniform \(v\in(0,1)\).
Then \(x=(m+v)/D\) is uniform on the unit interval. For \(n=m+j\)
the displayed test is precisely
\[
                    |x-n/D|<h(n)/D.
\]
Reduce \(n/D=a/d\). Each reduced pair with \(d\mid D\) occurs once,
including all integer translates. Since \(\gcd(n,D)=D/d\), the radius
depends only on \(d\).

Koukoulopoulos, Maynard and Yang \cite[Theorem~2 and the following
remark, p.~3 of the preprint]{kmy} give the asserted
variance bound, with exponent \(1/2\) in their error term, for the count
of reduced pairs with \(d\le D\) and \(|x-a/d|<\psi(d)/d\),
\(0\le\psi(d)\le1/2\). The constant is uniform down to mean zero.
One may extend the function by \(1/2\) beyond the cutoff to meet a
divergence hypothesis.

Our required width parameter is
\[
                 \psi(d)=\frac{d\,h(n)}D=\frac{h(n)}{\gcd(n,D)}.
\]
It can exceed \(1/2\) when the gcd is small. We may enlarge \(D\)
without changing the law of the original count, since \(m\bmod D_0'\)
remains uniform. Take \(D=D_0'M\) with \(M\) a product of fresh
primes above \(2\max h\). Retain just the centers with
\(\gcd(n,M)>1\). This condition depends only on \(d\), and a single
fresh prime in the gcd now ensures \(\psi(d)\le1/2\). Put
\(\psi(d)=0\) on the other denominators. The omitted count is bounded
by \(2\max h\), with mean at most \(2(\max h)\varphi(M)/M\) by uniform
residues. This tends to zero as more primes are used. Thus the retained
counts approximate the original count in second mean.

Every bounded \(h\) as stated is approximable in probability, with the
same bound, by functions of finitely many capped valuations, equivalently
functions of such a gcd. Only finitely many shifts enter, so the count
again converges in second mean. Taking \(h=(L/2)\ind_S\) and translating
gives \eqref{fac} by subtracting the mean from the second moment.
\end{proof}

The coefficient one on \(\lambda\) in the variance estimate matters.
It eliminates the linear term entirely in \eqref{fac}.

\section{Changing a single entry in a long interval}

We prove Theorem~\ref{rigid}. Suppose that resampling the upper digits
at one prime can change \(T\), but that the opportunity for a change
at any one site has very small probability \(\mu\).
On a fixed interval we would almost never see it. On a much longer
interval we risk seeing several changes whose effects cancel.
We therefore choose a length near \(c/\mu\) for a small constant \(c\).
The aim is a fixed positive probability of exactly one change, well
inside the interval. Before and after it the difference of the two
carries is multiplied by \(b\) at every step. Integrality will make
those two long stretches incompatible with an isolated change.

\subsection{Which changes should be counted?}

Assume \eqref{rec}. Fix a prime power \(P=p^a\), \(a\ge1\).
Given the valuations \(u\) away from \(p\), let \(T_e(u)\) be the value
at \(v_p=e\). Each finite section is defined almost everywhere.
Consider the event
\[
 S=\{v_p\ge a,\ T_{v_p}(u)\ne T_{a-1}(u)\},
             \qquad \mu=\Prob(S)\le 1/P .
\]
Using the same comparison value at every level is useful. Take \(U,V\)
with the same coordinates away from \(p\) and the same residue modulo
\(p^{a-1}\), and sample their remaining \(p\)-digits independently.
At a translated site where the shared residue is nonzero, the two
valuations agree. At a zero residue, each input outside \(S\) gives
exactly the comparison value. Thus a single visit in one block and
none in the other will change exactly one entry.

\subsection{Why a change can occur in just one block}

Let \(N,N'\) count visits in the two blocks at offsets \(1,\ldots,L\),
with \(8\mid L\) and \(\lambda=L\mu\le1\). We condition once for the
whole interval, fixing all coordinates away from \(p\) and the common
residue modulo \(p^{a-1}\). The two blocks are then independent with
common conditional mean count \(Q\). Sites within either block can
still be strongly dependent.
We need to keep \(\E NN'=\E Q^2\) substantially below \(\lambda\).
The chance of a visit at one site conditional on the shared data
is a valuation function \(f\) at that site, bounded by \(1/p\).
Indeed at a zero shared residue the remaining digits after translation
are still uniform, and \(v_p\ge a\) requires one more zero digit.
Explicitly, there the chance is
\[
      \sum_{e\ge a}(1-1/p)p^{-(e-a+1)}
                         \ind_{\{T_e(u)\ne T_{a-1}(u)\}} .
\]
To apply Lemma~\ref{kcount} to the sum of the conditional probabilities,
write \(pf=\int_0^1\ind_{\{pf>t\}}\,dt\). Each level set is a
valuation event. Let \(N_t\) count visits by the first block to
\(\{pf>t\}\) and
\(\lambda_t=\E N_t\). Then \(pQ=\int_0^1 N_t\,dt\) and
\(\int_0^1\lambda_t\,dt=p\lambda\). Lemma~\ref{kcount}, the triangle
inequality in \(L^2\) and concavity of fractional powers give
\[
 \|Q\|_2\le\frac1p\int_0^1
   \big(\sqrt{\lambda_t}+\sqrt{C_0}\lambda_t^{3/4}+\lambda_t\big)\,dt
 \le\sqrt{\lambda/p}+\sqrt{C_0}\,p^{-1/4}\lambda^{3/4}+\lambda .
\]
Consequently \(\E NN'\le\lambda/p+O(\lambda^{5/4})\).

The largest possible leading loss from simultaneous visits is
\(\lambda/2\), at \(p=2\). Keeping the middle three quarters leaves
room for that loss and a long margin at both ends.
Put \(s=L/8\) and let \(N_{\rm mid}\) count first-block visits at
offsets \(s+1,\ldots,L-s\). Its mean is \(3\lambda/4\), and pointwise
\[
 \ind_{\{N_{\rm mid}=N=1,\ N'=0\}}
 \ge N_{\rm mid}-N(N-1)-NN'.
\]
Indeed a second visit in either block cancels at least the entire
middle count on the right. By \eqref{fac} the desired probability
is therefore at least
\[
        (3/4-1/p)\lambda-O(\lambda^{5/4})
                      \ge\lambda/4-O(\lambda^{5/4}).
\]
Choose a sufficiently small absolute \(c>0\). If \(0<\mu<c/16\),
take \(L=8\lfloor c/(8\mu)\rfloor\). Then \(c/2\le\lambda\le c\),
so the probability is at least \(c/16\), uniformly even for \(p=2\).

\subsection{Integrality on both sides of the change}

Write \(D_j=H(U+j)-H(V+j)\). On the event just found, both
\(D_s=b^sD_0\) and \(D_L=b^s D_{L-s}\) are multiples of \(b^s\).
If the four values of \(H\) at \(U+s,V+s,U+L,V+L\) all have
absolute value less than \(b^s/2\), these two differences have
absolute value less than \(b^s\) and must vanish.
The probability of any failure of these bounds is at most
\(4\Prob(|H|\ge b^s/2)\). This uses the unconditional Haar marginals.
We subtract this probability from the lower bound \(c/16\), without
conditioning on the isolated change.
But if \(D_s=0\) and the change is at \(j\), then
\[
                 D_L=-qb^{L-j}(T(U+j)-T(V+j))\ne0 .
\]
As \(P\to\infty\) through powers with positive \(\mu\), we would have
\(s\to\infty\) and the exceptional probability would tend to zero.
This contradicts the fixed lower bound. Almost sure finiteness of
\(H\) was enough to make the exceptional probability tend to zero.

It follows that \(\mu=0\) for every prime power beyond a common bound.
Cap each valuation at the largest exponent whose power is within the
bound, using zero if there is none. Resampling one coordinate with the
cap fixed preserves \(T\) almost surely, by the event \(S\) for the
first power above the bound. To pass to all coordinates, take two
independent samples given the caps and replace the first sample's
coordinates successively by the second's. Each intermediate sample has
Haar law and the value is unchanged after each finite step. Approximate
\(T\) in probability by an integer function of finitely many coordinates.
Once those have been replaced the approximants agree, so the two
values of \(T\) coincide almost surely. The finite vector of caps thus
determines \(T\). Below a cap the test \(v_p=e\) is the difference
of the tests \(p^e\mid U\) and \(p^{e+1}\mid U\). At the cap only one
test is needed. Expanding products proves the first condition from the second in
Theorem~\ref{rigid}.

\subsection{Reading the carry backwards}\label{backwards}

It remains to see how a periodic count gives a carry and why
concentration on a single residue also suffices. For a table of
period \(M\), take \(q=b^M-1\) and
\(H=q\sum_{j\ge1}b^{-j}T(U+j)\). The geometric series gives an
ordinary integer satisfying \eqref{rec}. After \(l\) steps of
\eqref{rec} the initial carry is multiplied by \(b^l\). Modulo
\(b^l\) we are left with the last \(l\) counts, each multiplied by
\(-q\), with the newest count in the units place. Reading backwards
from the terminal site and omitting the factor \(q\), put
\[
                  K(U)=-\sum_{i\ge0} b^i T(U-i)
                    \quad\text{in }\Z_b=\varprojlim_l\Z/b^l\Z .
\]
This means simply that the first \(l\) terms give the residue modulo
\(b^l\). By translation the negative of this residue has the law in
the third condition. A periodic table gives only finitely many values
of \(K\). In general the largest residue probabilities decrease, and
a positive lower bound gives an atom of \(K\). Indeed, from residues
of mass at least that bound at arbitrarily large depths, extract a
subsequence constant modulo each fixed power. The nested limiting
residues retain at least that mass.

If \(z\) is an atom, the event \(K=z\) meets a positive translate of
itself in positive measure, since otherwise its translates would be
disjoint up to null sets. Iterating
\(K(U+1)=bK(U)-T(U+1)\) through such a return of length \(l\) gives
\((b^l-1)z\in\Z\). With \(q=b^l-1\), the positive-probability event
\(qK\in\Z\) is forward invariant, hence has full measure by ergodicity.
Now \(H=qK\) satisfies \eqref{rec} in ordinary integers, which embed
injectively in \(\Z_b\). This proves Theorem~\ref{rigid}.

\section{Why the real tails must be large}\label{real}

We now prove Theorem~\ref{huge}. The two steps use different sampling
laws. Rationality requires \(qR_A(m)\) to be integral at \emph{every}
ordinary cut. We can therefore use any sampling law that transfers
this condition to the real remainder at \(U\). We use logarithmic
weights because they control large divisors. For the conclusion in
natural density we will instead exhibit finite periodic tests that
certify the required inequalities.

\subsection{A finite logarithmic moment would suffice for convergence}\label{finite}

Put \(h(U)=\log_2(1+F_A(U))\), allowing infinity. Suppose
\(\E h<\infty\). Then \(\sum_{j\ge1}\Prob(h(U+j)>j/2)<\infty\).
Indeed each summand is \(\Prob(h(U)>j/2)\) by stationarity, so the
sum is bounded by \(2\E h\). Almost surely \(2^{-j}F_A(U+j)\)
is eventually at most \(2^{-j/2}\) and the series \(R_A(U)\) in
\eqref{tail} converges on the real line. We show that its law is the limit at ordinary cuts
sampled with weights \(1/m\) through \(X\), normalized by
\(H_X=\sum_{m\le X}1/m\).

The reason for these weights is the exact identity, for \(n\le2X\),
\[
  \Prob\Big(\prod_{p\le2X}p^{v_p(U)}=n\Big)
       =\frac1n\prod_{p\le2X}(1-1/p)\gg\frac1{n H_X}
\]
by Mertens' product theorem \cite{mertens}. The events for distinct
\(n\) are disjoint. On the event for \(n\), all divisors of \(n\)
divide \(U\). Thus for fixed \(j\) and \(X\ge j\), the probability at \(m+j\)
of seeing a selected divisor larger than \(D\) is at most a constant
depending on \(j\) times the corresponding probability at \(U\), since
\(1/m\le(1+j)/(m+j)\). The latter tends to zero with \(D\). Finite
divisibility tests have their usual limiting frequencies in these
logarithmic samples by summation by parts. Truncating the divisors
therefore gives joint convergence at any finite list of positive offsets.

For \(J< j\le m\) we have the better comparison \(1/m\le2/(m+j)\).
The chance of any \(h(m+j)>j/2\) in this range is
\(O(\sum_{j>J}\Prob(h(U)>j/2))\), uniformly in \(X\). Otherwise these
terms cost at most \(\sum_{j>J}2^{-j/2}\). Terms beyond \(m\) cost
\(O((m+1)2^{-m})\), tending to zero in probability. This proves
the claimed convergence by truncation.

If \(qx_A\in\Z\), the closed set \(q^{-1}\Z\) contains every ordinary
remainder, hence \(R_A(U)\) almost surely. Thus \(H=qR_A\) is a
finite integer carry for \(T=F_A\) with \(b=2\), by \eqref{tail}.
Theorem~\ref{rigid} would make \(F_A(U)\) bounded almost surely.
But any \(k\) distinct members of \(A\) divide \(U\) simultaneously
with probability at least \(1/M\), where \(M\) is their least common
multiple. Hence for infinite \(A\), rationality forces \(\E h=\infty\).

\subsection{From infinite mean to visits on the right}\label{visits}

From here on we use only \(\E h=\infty\). Fix \(a>0\) and an
integer \(J\ge0\). For each positive integer \(M\) use
Lemma~\ref{kcount} with
\[
              h_M=\min\{M,(\lfloor h/a\rfloor-J)_+\},
              \qquad h_M=M\ \text{if }h=\infty.
\]
The mean \(\lambda=2\E h_M\) of the count tends to infinity.
By Chebyshev's inequality the probability of no visit is at most
\(1/\lambda+C_0/\sqrt\lambda\), which tends to zero.
Reflection \(U\mapsto -U-1\) sends an offset \(j\) to \(1-j\),
preserving the test because \(h_M\) is unchanged by sign. It exchanges
the positive and nonpositive offsets. Letting \(M\to\infty\), we find
that with probability at least \(1/2\) there is
a positive \(l\) with \(h(U+l)\ge a(l+J)\). By stationarity
we may replace \(U\) by \(U+J\), giving some \(j>J\) with
\(h(U+j)\ge aj\). Letting \(J\to\infty\) gives probability at least
\(1/2\) that the limsup of \(h(U+j)/j\) is at least \(a\). This limsup
is invariant under translation by one. Ergodicity, then all integer
\(a\), give an infinite limsup almost surely.

Take \(a>c\). For large \(j\) we have \(2^{aj}-1>C2^{cj}\), so
\eqref{big} holds at least \(k\) times beyond \(J\) almost surely.
Restricting both the offsets and the divisors counted
to finite initial intervals increases the probability to one as the
intervals grow. Each restricted test is periodic, so its probability
is exactly its natural density on the integers. The unrestricted
event contains every such test and therefore has natural density one.
This proves Theorem~\ref{huge}.

\subsection{A Liouville sum with the same large contributions}\label{conclusion}

The proof gives a stronger test. A point is an atom of a probability
law if the law gives that point positive mass.

\begin{corollary}\label{atom}
Let \(A\) be infinite. Suppose the phases \(2^m x_A\bmod1\), with
\(m\) uniform on \(1,\ldots,X\), have a limiting distribution on the
circle as \(X\to\infty\). If that distribution has an atom, the full
conclusion of Theorem~\ref{huge} holds for \(A\).
\end{corollary}

\begin{proof}
Suppose \(\E h<\infty\). The ordinary limiting law is also the limit
under logarithmic sampling, by partial summation applied to each
continuous test function. By Section~\ref{finite} this is the law of
\(Z=R_A(U)\bmod1\). If \(Z\) has an atom \(z\), the event \(Z=z\)
meets one of its positive translates in positive measure, as in
Section~\ref{backwards}. For such a return of length \(l\), doubling
gives \((2^l-1)z=0\) on the circle. Thus with \(q=2^l-1\), the event
\(\{qZ=0\}\) has positive probability. It is forward invariant and so
has probability one. Now \(qR_A(U)\) is an integer almost surely,
giving exactly the contradiction in Section~\ref{finite}.
Hence \(\E h=\infty\) and Section~\ref{visits} applies.
\end{proof}

For comparison, when \(\sum_{d\in A}1/d<\infty\), the ordinary
limiting law exists by \cite[Theorem~3]{frequencies}. In this case
\(\E h\le\E F_A(U)=\sum_{d\in A}1/d\). The proof above shows that
the finite logarithmic moment alone guarantees atomlessness under
logarithmic sampling for infinite \(A\).

Take \(Z=0\) and \(E=\varnothing\) in Theorem~\ref{phase}.
The resulting set \(A\) has density zero and \(x_A\) is Liouville.
Its ordinary phases converge in distribution to the point mass at
zero, so Corollary~\ref{atom} gives every large contribution required
by Theorem~\ref{huge}. At a random cut, each count is finite almost
surely and the circle series vanishes exactly. Yet the real series
diverges almost surely, since Section~\ref{visits} gives
\[
     \limsup_{j\to\infty}\frac{\log_2(1+F_A(U+j))}{j}=\infty .
\]
How close is this to a rational example? For every fixed positive
integer \(q\) and every \(\eta>0\), we have
\[
       \|qR_A(m)\|<\eta
       \quad\text{on a set of ordinary cuts of natural density one}.
\]
Indeed the distance is at most \(q\|2^m x_A\|\), which tends to zero
in probability under uniform sampling. Yet \(qR_A(m)\) is never an
integer, even at a single ordinary cut, since \(2^m x_A-R_A(m)\)
is an integer and \(x_A\) is transcendental. Erd\H{o}s's question
remains open. A counterexample would require one infinite selection
and one positive integer \(q\) giving exact integrality at every cut.

\newpage
\section*{Verification}
An independent AI audit on 27 December 2026 checked the mathematics
and exposition of the ten-page draft, including Theorems~1--4 and
Lemmas~5--6, and reproduced its finite checks. Sections~\ref{ones},
\ref{union} and \ref{conclusion} incorporate further arguments from
that audit.

From the root of the extracted verification archive run
\texttt{python3 -I checks/check.py} and compare the output with
\texttt{checks/expected-output.txt}.

The program checks finite instances of the ordinary carry identity,
the subset reversals, the sign in \eqref{plus}, the changing
targets in Section~\ref{ones}, the even blocks in Section~\ref{union},
the count by reduced fractions in Lemma~\ref{kcount} and the integer
recurrence in several bases. The limiting assertions are proved in
the text.

\end{document}